\documentclass[11pt]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,array}
\usepackage[table]{xcolor}
\usepackage{url}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\definecolor{neg}{RGB}{255,222,173}
\definecolor{note}{RGB}{242,243,245}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\OO}{\mathbb{O}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\F}{\mathbb{F}_2^3}
\newcommand{\eps}{\varepsilon}
\newcommand{\xor}{\oplus}
\newcommand{\rk}{\operatorname{R}}
\newcommand{\brk}{\underline{\operatorname{R}}}
\newcommand{\dual}{\vee}
\newcommand{\TO}{T_{\OO}}
\newcommand{\checkpoint}[1]{\par\smallskip\noindent\colorbox{note}{\parbox{\dimexpr\linewidth-2\fboxsep}{\small\textbf{In one line.} #1}}\par\smallskip}

\title{Real octonion multiplication has border rank at most 23\\[4pt]
\large An explicit degeneration, explained from first principles}
\author{V.\,R.~Alagappan\\[2pt]\small Indian Institute of Science Education and Research (IISER) Tirupati}
\date{December 2026}

\begin{document}
\emergencystretch=2em
\maketitle

\begin{abstract}
How many real multiplications are needed to multiply two octonions? The
naive count is $64$, the best known exact algorithm uses $24$, and the best
proven lower bound is $18$. We show that if one is allowed to
\emph{approximate}, $23$ multiplications suffice: the multiplication tensor
$\TO$ of the real octonions has real border rank at most $23$.
The proof is an explicit one-parameter family $S(t)$ of sums of $23$ real
rank-one tensors, with entries in $\Q(t)$, satisfying the exact identity
$S(t)=\TO+tC_1+t^2C_2$. Nine terms come from a Fourier transform on
$\mathbb F_2^3$, which handles all but $21$ of the sixty-four signed entries
of $\TO$. The remaining $21$ entries fall into seven triples, and each
triple is the derivative of a single rank-one tensor, so it can be produced
by \emph{two} terms in the limit rather than three. Hence $9+7\cdot 2=23$.
To our knowledge this is the first upper bound below $24$ on any real
rank-type invariant of octonion multiplication; with a recent complex lower
bound it gives $16\le\brk_{\R}(\TO)\le 23$. The paper is written to be
self-contained: it develops tensors, rank, border rank, the octonions and
the Fourier transform from scratch, and it ends with three layers of
verification, including a formalization in Lean~4 with Mathlib that
compiles with no \texttt{sorry} and only the three standard axioms.
\end{abstract}

\tableofcontents
\bigskip

%=====================================================================
\section{Introduction}\label{sec:intro}
%=====================================================================

\subsection{Counting multiplications}

Multiply two complex numbers. Expanding $(a+bi)(c+di)=(ac-bd)+(ad+bc)i$
looks like it needs four real products. A trick usually credited to Gauss
needs only three:
\[
 (a+bi)(c+di)=(ac-bd)+\bigl((a+b)(c+d)-ac-bd\bigr)\,i,
\]
using the products $ac$, $bd$ and $(a+b)(c+d)$. The rule of this game is that
additions, subtractions and multiplications by fixed constants are free;
only a product of two quantities that both depend on the input is counted.
The minimum number of such products needed to compute a bilinear map is its
\emph{rank}, and it is one of the basic measures of algebraic complexity
\cite{BCS}.

The same question for the quaternions $\HH$ is harder: sixteen products
naively, and exactly eight in the best algorithm (Howell and Lafon
\cite{HowellLafon}, who prove eight necessary and sufficient over the reals). For the octonions $\OO$, the eight-dimensional
non-associative division algebra, the naive count is $64$, and the exact
real rank is unknown. In the second half of 2026 several preprints and
code repositories narrowed it: Jain proved $\rk_{\R}(\TO)\ge18$ and
$\rk_{\R}(\TO)\le25$ \cite{Jain}, and explicit exact algorithms with $24$
products were then given by Marsza{\l}ek \cite{Marszalek24} and Chen
\cite{Chen}. All of these works, like the ones cited next, are recent and
unrefereed. Over the
complex numbers one can do better: octonions and split octonions have the
same complexification, and Pullagurla's exact $21$-term decomposition of the
split octonions \cite{Pullagurla} gives $\rk_{\C}(\TO)\le 21$, while
Hopkins proves $16\le\brk_{\C}(\TO)\le18$ for the complex \emph{border}
rank \cite{HopkinsOct}. A complex algorithm does not give a real one,
because its coefficients are complex numbers. So, to our knowledge, until
now the best real upper bound on any such invariant was $24$.

\subsection{Approximate algorithms and border rank}

There is a second, subtler notion of cost. Suppose a family of algorithms,
indexed by a small parameter $t$, computes the product only approximately,
with an error that tends to $0$ with $t$, and uses at most $r$ products for
every $t$. We then say the \emph{border rank} is at most $r$. Border rank
was introduced to study approximate matrix multiplication \cite{BCLR} and is
now central in the geometry of tensors \cite{Landsberg}. It can be strictly
smaller than rank. The smallest example, which we recall in
Section~\ref{sec:tensors}, is a tensor of rank $3$ that is a limit of tensors
of rank $2$. Our main result uses exactly this phenomenon.

\begin{theorem}[Main result]\label{thm:main}
The multiplication tensor $\TO$ of the real octonions has real border rank
$\brk_{\R}(\TO)\le 23$. More precisely, there are fixed real tensors
$C_1,C_2$ and, for every real $t\neq0$, an explicit sum $S(t)$ of $23$
real rank-one tensors with entries in $\Q(t)$, such that
\[
 S(t)=\TO+t\,C_1+t^2\,C_2\qquad(t\ne0),
\]
so that $S(t)\to\TO$ as $t\to0$.
\end{theorem}

\begin{corollary}\label{cor:range}
$16\le\brk_{\R}(\TO)\le 23$.
\end{corollary}

The lower bound is not ours: a real family converging to $\TO$ is also a
complex one, so $\brk_{\R}(\TO)\ge\brk_{\C}(\TO)\ge16$ by Hopkins
\cite{HopkinsOct}.

\subsection{What is new, and what is not}

The ingredients are classical: the Fourier transform on $\mathbb F_2^3$,
and the fact that three ``corner'' entries of a tensor can be produced from
two rank-one terms in a limit (the same mechanism that makes the $W$ tensor
of quantum information have border rank~$2$). The new observation is
combinatorial: the $21$ entries of $\TO$ that the Fourier part gets wrong
can be partitioned into seven triples of exactly the right shape
(Table~\ref{tab:tripods}). Each triple saves one term, which takes the
count from $9+21=30$ down to $9+14=23$.

We stress two limits at the outset. First, Theorem~\ref{thm:main} is
\emph{not} a $23$-multiplication algorithm: the individual rank-one terms
have coefficients proportional to $1/t$ and blow up as $t\to0$ (see
Section~\ref{sec:meaning}). Whether the exact real rank is $24$ or smaller is
left open. Second, we do not prove a lower bound beyond $16$, so we do not
know whether $23$ is optimal for the border rank.

\subsection{How to read this paper}

Sections~\ref{sec:tensors} and~\ref{sec:oct} build the language from
scratch: bilinear maps as tensors, rank and border rank, and the octonions as
a concrete array of $\pm1$ entries. Section~\ref{sec:idea} explains the
strategy and the cost accounting in plain terms. Sections~\ref{sec:base},
\ref{sec:tripods} and~\ref{sec:proof} carry it out and prove
Theorem~\ref{thm:main}. Section~\ref{sec:meaning} discusses what the theorem
does and does not say, and records two structural facts about the
construction. Section~\ref{sec:verify} describes the three layers of
verification, down to a machine-checked proof in Lean. A reader who already
knows tensor rank can skip to Section~\ref{sec:oct}. A reader in a hurry can
read Section~\ref{sec:idea}, Table~\ref{tab:tripods} and the proof in
Section~\ref{sec:proof}.

%=====================================================================
\section{From multiplication to tensors}\label{sec:tensors}
%=====================================================================

\subsection{A bilinear map is an array of numbers}

Let $f:\R^n\times\R^n\to\R^n$ be bilinear. Writing $x=(x_p)$, $y=(y_q)$,
bilinearity means that each output coordinate is a combination of the $n^2$
products $x_py_q$:
\[
 f(x,y)_m=\sum_{p,q}T_{pqm}\,x_py_q .
\]
The $n\times n\times n$ array $T=(T_{pqm})$ is the \emph{structure tensor}
of $f$; it carries the same information as $f$ itself. For the octonions
$n=8$ and $T$ has $512$ entries. For $e_p^\dual$ the $p$-th coordinate
function on the input and $e_m$ the $m$-th basis vector of the output, write
\[
 E_{pqm}:=e_p^\dual\otimes e_q^\dual\otimes e_m,
\qquad T=\sum_{p,q,m}T_{pqm}\,E_{pqm},
\]
so $E_{pqm}$ is the tensor with a single $1$ in position $(p,q,m)$.

\subsection{Rank: counting the essential products}

A tensor of the form $\alpha\otimes\beta\otimes u$, with $\alpha,\beta$
linear forms on the two inputs and $u$ an output vector, is called
\emph{rank one}. It is the bilinear map $(x,y)\mapsto\alpha(x)\beta(y)\,u$:
a single product $\alpha(x)\beta(y)$ of two linear forms, then spread over
the output by $u$. Computing $f$ with $r$ products means writing
\[
 T=\sum_{k=1}^{r}\alpha_k\otimes\beta_k\otimes u_k .
\]
The least such $r$ is the \emph{rank} $\rk(T)$. Over $\R$ and over $\C$ the
rank can differ, so we write $\rk_{\R}$ and $\rk_{\C}$.

\begin{example}[Gauss]
For the complex numbers, with inputs $x=(a,b)$ and $y=(c,d)$ and outputs
(real part, imaginary part), $T_{\C}$ is $2\times2\times2$. Gauss's identity
is the decomposition
\[
 T_{\C}=e_0^\dual\otimes e_0^\dual\otimes(e_0-e_1)
 +e_1^\dual\otimes e_1^\dual\otimes(-e_0-e_1)
 +(e_0^\dual+e_1^\dual)\otimes(e_0^\dual+e_1^\dual)\otimes e_1,
\]
whose three rank-one terms are the products $ac$, $bd$ and $(a+b)(c+d)$.
So $\rk_{\R}(T_{\C})\le3$, and in fact $=3$.
\end{example}

\subsection{Border rank: allowing a limit}

The set of tensors of rank at most $r$ is in general not closed. A
tensor can be approximated arbitrarily well by tensors of rank $\le r$
without itself having rank $\le r$.

\begin{definition}
The \emph{border rank} $\brk(T)$ is the least $r$ such that $T$ is the limit
(in the usual Euclidean topology on the space of real arrays) of tensors of
rank at most $r$. Equivalently here: there are tensors $S(t)$, each a sum of
at most $r$ rank-one tensors for every $t\ne0$ near~$0$, with
$S(t)\to T$ as $t\to0$.
\end{definition}

Taking $S(t)\equiv T$ shows $\brk(T)\le\rk(T)$. The key example, which is
the engine of our construction, is the following.

\begin{example}[The $W$ tensor]\label{ex:W}
Let $a,a'$ be independent vectors in the first space, $b,b'$ in the second,
$c,c'$ in the third, and put
\[
 W:=a'\otimes b\otimes c+a\otimes b'\otimes c+a\otimes b\otimes c'.
\]
It has rank~$3$ (a standard fact \cite{BCS,Landsberg}), so exactly it
needs three products. But expanding the product of three sums gives
\[
 \frac{1}{t}\Bigl[(a+ta')\otimes(b+tb')\otimes(c+tc')-a\otimes b\otimes c\Bigr]
 =W+t\bigl(a'\otimes b'\otimes c+a'\otimes b\otimes c'+a\otimes b'\otimes c'\bigr)
 +t^2\,a'\otimes b'\otimes c'.
\]
The left side is a sum of \emph{two} rank-one tensors for every $t\ne0$,
and it tends to $W$ as $t\to0$. So $\brk(W)\le2$, and since rank-one tensors
form a closed set, $\brk(W)=2<3=\rk(W)$.
\end{example}

There is a way to see the identity without computing. The trilinear map
$(a,b,c)\mapsto a\otimes b\otimes c$ has a derivative; $W$ is that derivative
at $(a,b,c)$ in the direction $(a',b',c')$, and a derivative can be
approximated by a difference quotient. A difference quotient uses two
evaluations. This is why three entries can cost two terms in the limit.

\checkpoint{Rank counts exact products; border rank counts products when
a vanishing error is allowed. The $W$ tensor, three terms in disguise, costs
only two in the limit. Our construction finds seven copies of this in the
octonion tensor.}

%=====================================================================
\section{The octonion multiplication tensor}\label{sec:oct}
%=====================================================================

\subsection{Doubling}

The complex numbers are pairs of reals, the quaternions are pairs of
complex numbers, and the octonions are pairs of quaternions. In each step
we double and use the same formula. Given an algebra $A$ with an
involution $a\mapsto\bar a$, form $A\oplus A\ell$ with
\[
 (a+b\ell)(c+d\ell)=(ac-\bar d\,b)+(da+b\bar c)\,\ell,
\qquad
\overline{a+b\ell}=\bar a-b\ell .
\]
This is the Cayley--Dickson construction (see \cite{Baez} for a survey).
Starting from $\R$ and doubling three times gives $\C$, $\HH$, $\OO$.
Each doubling costs a property: $\HH$ is not commutative, $\OO$ is not even
associative. We use the standard basis
\[
 e_0=1,\ e_1=i,\ e_2=j,\ e_3=k,\ e_4=\ell,\ e_5=i\ell,\ e_6=j\ell,\ e_7=k\ell,
\]
and write $\TO$ for the structure tensor of multiplication in this basis.

\subsection{The basis multiplies like $\mathbb F_2^3$ up to sign}

Index the basis vectors by three bits: $p\in\{0,\dots,7\}$ is read as
$(p_0,p_1,p_2)\in\F$ in binary, with $i,j,\ell$ corresponding to the three
bits. We write $\xor$ for addition in $\F$, which is bitwise XOR. Note
$e_3=k$ has index $3=1\xor2$, matching $k=ij$.

\begin{lemma}\label{lem:xor}
For all $p,q\in\F$ there is a sign $\eps(p,q)\in\{\pm1\}$ with
$e_pe_q=\eps(p,q)\,e_{p\xor q}$. Moreover $\eps(p,0)=\eps(0,q)=1$,
$\eps(p,p)=-1$ for $p\ne0$, and $\eps(q,p)=-\eps(p,q)$ for $p\ne q$ both
nonzero.
\end{lemma}
\begin{proof}
Induct on the number of doublings. For $\R$ there is one basis vector and
nothing to prove. Suppose the claim holds for $A$ with basis $\{e_p\}$, and
recall $\bar e_0=e_0$, $\bar e_p=-e_p$ for $p\ne0$. Give $e_p\ell$ the index
$(p,1)$, so that $(p,1)\xor(q,1)=(p\xor q,0)$ and so on. The doubling formula
$(a+b\ell)(c+d\ell)=(ac-\bar d\,b)+(da+b\bar c)\ell$ gives
\[
 e_p\cdot e_q=e_pe_q,\qquad
 e_p\cdot(e_q\ell)=(e_qe_p)\ell,\qquad
 (e_p\ell)\cdot e_q=(e_p\bar e_q)\ell,\qquad
 (e_p\ell)(e_q\ell)=-\,\bar e_q\,e_p .
\]
By the induction hypothesis each right-hand side is $\pm$ a single basis
vector, with index $p\xor q$ in the stated convention. That proves the first
claim. The next two are immediate ($e_0=1$, and each $e_p^2=-1$ for
$p\ne0$). For the last, take $p\ne q$ nonzero. The product $e_pe_q$ is
$\pm e_{p\xor q}$ with $p\xor q\ne0$, hence purely imaginary, and the
involution reverses products, so
$-e_pe_q=\overline{e_pe_q}=\bar e_q\bar e_p=e_qe_p$.
\end{proof}

\subsection{A census of the sixty-four entries}

By Lemma~\ref{lem:xor}, the tensor has exactly one nonzero entry in each
position $(p,q,p\xor q)$, namely
\[
 \TO=\sum_{p,q\in\F}\eps(p,q)\,E_{p,q,p\xor q},
\]
so $64$ nonzero entries, all $\pm1$, out of $512$. Table~\ref{tab:signs}
lists the signs. They sort into four families:
\begin{itemize}
\item $15$ cells with $p=0$ or $q=0$: all $+1$ (multiplying by $1$);
\item $7$ cells with $p=q\ne0$: all $-1$, since $e_p^2=-1$;
\item $21$ cells with $p\ne q$ both nonzero and $\eps=+1$;
\item $21$ cells with $p\ne q$ both nonzero and $\eps=-1$.
\end{itemize}
The last two numbers agree because anticommutation
(Lemma~\ref{lem:xor}) pairs every off-diagonal cell with its mirror, one of
each pair being positive and the other negative. Total
$15+7+21+21=64$. We give the last family a name:
\[
 \mathcal N:=\{(p,q,p\xor q):p,q\ne0,\ p\ne q,\ \eps(p,q)=-1\},\qquad|\mathcal N|=21 .
\]
These are the shaded cells of Table~\ref{tab:signs}, the \emph{negative
off-diagonal cells}. Apart from the seven diagonal cells, they are the only
place where the octonions differ in sign from the pure ``group'' tensor we
meet next.

\begin{table}[htbp]
\centering
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}c|cccccccc@{}}
$p\backslash q$ & 0&1&2&3&4&5&6&7\\ \midrule
0 & $+$ & $+$ & $+$ & $+$ & $+$ & $+$ & $+$ & $+$ \\
1 & $+$ & $-$ & $+$ & \cellcolor{neg}$-$ & $+$ & \cellcolor{neg}$-$ & \cellcolor{neg}$-$ & $+$ \\
2 & $+$ & \cellcolor{neg}$-$ & $-$ & $+$ & $+$ & $+$ & \cellcolor{neg}$-$ & \cellcolor{neg}$-$ \\
3 & $+$ & $+$ & \cellcolor{neg}$-$ & $-$ & $+$ & \cellcolor{neg}$-$ & $+$ & \cellcolor{neg}$-$ \\
4 & $+$ & \cellcolor{neg}$-$ & \cellcolor{neg}$-$ & \cellcolor{neg}$-$ & $-$ & $+$ & $+$ & $+$ \\
5 & $+$ & $+$ & \cellcolor{neg}$-$ & $+$ & \cellcolor{neg}$-$ & $-$ & \cellcolor{neg}$-$ & $+$ \\
6 & $+$ & $+$ & $+$ & \cellcolor{neg}$-$ & \cellcolor{neg}$-$ & $+$ & $-$ & \cellcolor{neg}$-$ \\
7 & $+$ & \cellcolor{neg}$-$ & $+$ & $+$ & \cellcolor{neg}$-$ & \cellcolor{neg}$-$ & $+$ & $-$ \\
\end{tabular}
\caption{The signs $\eps(p,q)$ in $e_pe_q=\eps(p,q)e_{p\xor q}$. The $21$
shaded cells form $\mathcal N$. The diagonal $p=q\ne0$ is the other family of
minus signs.}
\label{tab:signs}
\end{table}

\begin{table}[htbp]
\centering
\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}ll@{}}
\toprule
Symbol & Meaning\\ \midrule
$\F$, $\xor$ & the group $(\mathbb Z/2)^3$; indices $0,\dots,7$ with bitwise XOR\\
$E_{pqm}$ & the tensor with a single $1$ in cell $(p,q,m)$\\
$\eps(p,q)$ & sign in $e_pe_q=\eps(p,q)e_{p\xor q}$\\
$\mathcal N$ & the $21$ negative off-diagonal cells\\
$\chi_s$ & the character $p\mapsto(-1)^{s\cdot p}$ of $\F$ (a $\pm1$ vector of length $8$)\\
$\kappa$ & the vector $(-1,1,1,1,1,1,1,1)$\\
$B,\ D$ & the nine-term base tensor, and the correction with $\TO=B+D$\\
tripod & three cells $\{(u,b,c),(a,v,c),(a,b,w)\}\subset\mathcal N$\\
$S(t)$ & the $23$-term family with $S(t)\to\TO$\\
\bottomrule
\end{tabular}
\caption{Notation used from here on.}
\end{table}

%=====================================================================
\section{The idea in plain words}\label{sec:idea}
%=====================================================================

\subsection{Step 1: if there were no signs, the Fourier transform solves it}

Suppose, for a moment, that every $\eps(p,q)$ were $+1$. The resulting
tensor $G=\sum_{p,q}E_{p,q,p\xor q}$ is the multiplication of the
\emph{group algebra} $\R[\F]$: basis elements $g_p$ with $g_pg_q=g_{p\xor q}$.
This is convolution on the group $\F$, and convolution is turned into
pointwise multiplication by the Fourier transform. On $\F$ the Fourier
transform is the Walsh--Hadamard transform, and the characters are the
eight $\pm1$ vectors $\chi_s(p)=(-1)^{s\cdot p}$. Because
$\chi_s(p)\chi_s(q)=\chi_s(p\xor q)$, character values multiply, and the
orthogonality relation $\sum_s\chi_s(r)=8\,[r=0]$ yields
\[
 G=\frac18\sum_{s\in\F}\chi_s\otimes\chi_s\otimes\chi_s .
\]
Eight rank-one terms, one for each character. The Fourier transform has
reduced $64$ products to $8$.

\subsection{Step 2: the diagonal signs are cheap}

The octonions have signs, and they are not removable by relabelling: the
algebra is a division algebra and is not associative, so it is not a
group algebra. But the signs come in two kinds. Look at Table~\ref{tab:signs}.
The diagonal cells $p=q$ are exactly the cells with output index $m=p\xor q=0$,
and seven of them ($p\ne0$) are $-1$. Flipping the sign of the output
coordinate $e_0$ fixes all seven at once, costing nothing: replace the output
$\chi_s$ by $\kappa\chi_s$ with $\kappa=(-1,1,\dots,1)$. It also flips the
eighth diagonal cell $(0,0,0)$, which should stay $+1$. One extra rank-one term
$2E_{000}$ repairs it. The cost so far is $8+1=9$ terms, and the result
is a tensor $B$ that agrees with $\TO$ everywhere \emph{except} on the
$21$ cells of $\mathcal N$ (Lemma~\ref{lem:diff} below).

\subsection{Step 3: the remaining 21 cells}

The remaining discrepancy is $D=\TO-B=-2\sum_{\mathcal N}E_{pqm}$:
twenty-one single entries. Each is a rank-one tensor, so the naive total is
$9+21=30$. This is already respectable, but we can do better by being
clever about \emph{which} entries we bundle. Three entries that sit in a
$W$-like corner configuration,
\[
 \{(u,b,c),\ (a,v,c),\ (a,b,w)\},
\]
form a $W$ tensor (Example~\ref{ex:W}), which costs two terms in the limit
instead of three. If $\mathcal N$ can be tiled by seven such triples, the
$21$ terms become $14$, and the total drops to $9+14=23$.
Section~\ref{sec:tripods} shows that such a tiling exists.

\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lcc@{}}
\toprule
 & terms & running total\\ \midrule
Fourier transform on $\F$ (all signs $+$) & $8$ & $8$\\
Fix the seven diagonal signs ($\kappa$, plus one term for $(0,0,0)$) & $1$ & $9$\\
$21$ corrections as $21$ separate terms & $21$ & $30$\\
$21$ corrections as $7$ tripods of $2$ terms each & $14$ & $\mathbf{23}$\\
\bottomrule
\end{tabular}
\end{center}

\checkpoint{Fourier transform for the sign-free part ($9$ terms with a small
fix), plus seven $W$-type triples for the $21$ leftover signs ($14$ terms in
the limit). Total $23$.}

%=====================================================================
\section{The nine-term base}\label{sec:base}
%=====================================================================

For $s,p\in\F$ let $\chi_s(p)=(-1)^{s\cdot p}$ with
$s\cdot p=s_0p_0+s_1p_1+s_2p_2\bmod2$. We view $\chi_s$ both as the linear
form $x\mapsto\sum_p\chi_s(p)x_p$ and as the output vector
$\sum_p\chi_s(p)e_p$. Put $\kappa(0)=-1$, $\kappa(r)=1$ for $r\ne0$, and
$\kappa\chi_s:=\sum_r\kappa(r)\chi_s(r)e_r$. Define
\begin{equation}\label{eq:base}
 B:=\frac18\sum_{s\in\F}\chi_s\otimes\chi_s\otimes(\kappa\chi_s)\;+\;2\,E_{000}.
\end{equation}
This is a sum of $8+1=9$ rank-one tensors.

\begin{lemma}\label{lem:base}
The entries of $B$ are $B_{pqm}=\kappa(m)\,[m=p\xor q]+2\,[p=q=m=0]$, where
$[\,\cdot\,]$ is $1$ if the condition holds and $0$ otherwise.
\end{lemma}
\begin{proof}
The coefficient of $E_{pqm}$ in the eight character terms is
\[
 \frac18\sum_s\chi_s(p)\chi_s(q)\,\kappa(m)\chi_s(m)
 =\frac{\kappa(m)}8\sum_s\chi_s(p\xor q\xor m).
\]
The map $s\mapsto(-1)^{s\cdot r}$ is a homomorphism $\F\to\{\pm1\}$ that is
nontrivial when $r\ne0$, so $\sum_s(-1)^{s\cdot r}=8$ if $r=0$ and $0$
otherwise. This gives $\kappa(m)[p\xor q\xor m=0]$. The term $2E_{000}$
adds $2$ at $(0,0,0)$ and nothing elsewhere.
\end{proof}

\begin{lemma}\label{lem:diff}
$\TO=B+D$, where $D:=-2\sum_{(p,q,m)\in\mathcal N}E_{pqm}$.
\end{lemma}
\begin{proof}
Both tensors vanish off the set $\{m=p\xor q\}$, so compare entries
there, by the census of Section~\ref{sec:oct}.
At $(0,0,0)$: $B=\kappa(0)+2=1=\eps(0,0)$.
At $(p,p,0)$ with $p\ne0$: $B=\kappa(0)=-1=\eps(p,p)$.
At cells with $p=0$ or $q=0$ and $m\ne0$: $B=1=\eps$.
At the remaining cells ($p,q\ne0$, $p\ne q$, so $m\ne0$): $B=1$, which equals
$\eps(p,q)$ if $\eps=+1$, and differs from it by exactly $-2$ if $\eps=-1$,
that is, on $\mathcal N$. Hence $\TO-B=D$.
\end{proof}

\begin{proposition}\label{prop:base9}
The base $B$ has exact real rank $9$. In particular nine terms cannot be
reduced to eight by improving the base alone.
\end{proposition}
\begin{proof}
At most nine terms are used in \eqref{eq:base}. For the lower bound, look at
the \emph{output slices} of $B$: contracting the output with a vector
$z\in\R^8$ gives the bilinear form
\[
 B(z)=\frac18\sum_s w_s\,\chi_s\chi_s^{\mathsf T}+2z_0\,e_0e_0^{\mathsf T},
 \qquad w_s:=\sum_r\kappa(r)\chi_s(r)z_r .
\]
Change coordinates on both inputs by $X_s=\chi_s(x)$, $Y_s=\chi_s(y)$, an
invertible linear change that does not affect rank. Then $\chi_s\chi_s^{\mathsf T}$
becomes $E_{ss}$, and since $x_0=\frac18\sum_sX_s$, the form $e_0e_0^{\mathsf T}$
becomes $\frac1{64}J$, with $J$ the all-ones matrix. The map $z\mapsto w$ is
invertible, with $z_0=\kappa(0)\cdot\frac18\sum_sw_s=-\frac18\sum_sw_s$. Hence
\[
 B(z)=\frac18\Bigl(\operatorname{diag}(w)-\frac{1}{32}\Bigl(\sum_sw_s\Bigr)J\Bigr),
\]
so the space of output slices is
$\mathcal S=\{\operatorname{diag}(c)+\lambda J:\lambda=-\frac1{32}\sum_rc_r\}$,
which has dimension $8$ (an element vanishes only if $\lambda=0$, and then
$c=0$). We checked this formula independently by exact computation.

If $B$ were a sum of eight rank-one terms $\alpha_k\otimes\beta_k\otimes u_k$,
every slice would lie in the span of the eight rank-one matrices
$\alpha_k\beta_k^{\mathsf T}$; as $\dim\mathcal S=8$, that span would equal
$\mathcal S$, so $\mathcal S$ would contain a nonzero rank-one matrix. It does
not. Let $N=\operatorname{diag}(c)+\lambda J\in\mathcal S$ have rank one. If
$\lambda=0$, $N$ is diagonal with $\sum_rc_r=0$, and a rank-one diagonal
matrix has a single nonzero entry, so $N=0$. If $\lambda\ne0$, scale to
$\lambda=1$: every off-diagonal entry of $N=ab^{\mathsf T}$ is $1$, which (as
$8\ge3$) forces all $a_i$ equal and all $b_j$ equal with $a_ib_j=1$; so the
diagonal entries are $1$ too, all $c_r=0$, and then $\lambda=0$, a
contradiction. Hence $\rk(B)\ge9$.
\end{proof}

%=====================================================================
\section{Seven tripods}\label{sec:tripods}
%=====================================================================

\subsection{The corner trick}

For indices $a,b,c,u,v,w\in\F$ and $t\ne0$, define
\begin{equation}\label{eq:tripod}
 P_{a,b,c,u,v,w}(t):=-\frac2t\,(e_a^\dual+te_u^\dual)\otimes
   (e_b^\dual+te_v^\dual)\otimes(e_c+te_w)\;+\;\frac2t\,E_{abc}.
\end{equation}
This is a sum of two rank-one tensors. Expanding the triple product exactly
as in Example~\ref{ex:W} (with $a,b,c$ the base point and $u,v,w$ the
direction) gives, for every $t\ne0$,
\begin{equation}\label{eq:laurent}
 P_{a,b,c,u,v,w}(t)=-2\bigl(E_{ubc}+E_{avc}+E_{abw}\bigr)
   -2t\bigl(E_{uvc}+E_{ubw}+E_{avw}\bigr)-2t^2E_{uvw}.
\end{equation}
The terms in $t^{-1}$ cancel exactly. As $t\to0$ the tensor $P$ tends to
$-2$ times the three corner entries
$(u,b,c)$, $(a,v,c)$, $(a,b,w)$. We call these three cells a
\emph{tripod}.

\subsection{Which triples are allowed}

A tripod is useful for us when all three of its cells are cells of
$\mathcal N$, in particular cells on the support $m=p\xor q$. That requires
\[
 c=u\xor b,\qquad c=a\xor v,\qquad w=a\xor b,
\]
and then each of $(u,b,c)$, $(a,v,c)$, $(a,b,w)$ has the form
$(p,q,p\xor q)$. These three equations say that the six indices are not
independent: given $a,b,u,v$ with $u\xor b=a\xor v$, the others are
determined.

\begin{lemma}\label{lem:partition}
The seven rows of Table~\ref{tab:tripods} are tripods in the above sense.
Their $21$ cells are pairwise distinct and are exactly the cells of
$\mathcal N$.
\end{lemma}
\begin{proof}
Each row satisfies the three equations. Each of the $21$ listed cells appears
among the shaded cells of Table~\ref{tab:signs}; the $21$ cells are
distinct (inspect the table), and $|\mathcal N|=21$, so they exhaust
$\mathcal N$.
\end{proof}

\begin{table}[htbp]
\centering
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}c c l@{}}
\toprule
$j$ & $(a,b,c;\,u,v,w)$ & tripod cells $(u,b,c),\ (a,v,c),\ (a,b,w)$\\
\midrule
1 & $(1,5,2;\,7,3,4)$ & $(7,5,2),\ (1,3,2),\ (1,5,4)$\\
2 & $(5,6,7;\,1,2,3)$ & $(1,6,7),\ (5,2,7),\ (5,6,3)$\\
3 & $(7,1,3;\,2,4,6)$ & $(2,1,3),\ (7,4,3),\ (7,1,6)$\\
4 & $(2,7,4;\,3,6,5)$ & $(3,7,4),\ (2,6,4),\ (2,7,5)$\\
5 & $(3,2,6;\,4,5,1)$ & $(4,2,6),\ (3,5,6),\ (3,2,1)$\\
6 & $(4,3,5;\,6,1,7)$ & $(6,3,5),\ (4,1,5),\ (4,3,7)$\\
7 & $(6,4,1;\,5,7,2)$ & $(5,4,1),\ (6,7,1),\ (6,4,2)$\\
\bottomrule
\end{tabular}
\caption{A partition of $\mathcal N$ into seven tripods.}
\label{tab:tripods}
\end{table}

\begin{remark}
We do not have a conceptual explanation of why $\mathcal N$ tiles this way.
An exhaustive search finds exactly $21$ tripods whose three cells all lie
in $\mathcal N$, and exactly three ways to choose seven of them that
partition $\mathcal N$. Table~\ref{tab:tripods} is one of them; the other two are listed in
Appendix~\ref{app:partitions}, and each gives a $23$-term family in the same
way. Understanding why these partitions exist, and whether they are related
by a symmetry of the octonions, is an open question.
\end{remark}

\subsection{A worked tripod}

Take row $1$: $(a,b,c;u,v,w)=(1,5,2;7,3,4)$. Then
\[
 P_1(t)=-\tfrac2t\,(e_1^\dual+te_7^\dual)\otimes(e_5^\dual+te_3^\dual)\otimes(e_2+te_4)
 +\tfrac2t\,E_{152},
\]
two rank-one terms for each $t\ne0$, and by \eqref{eq:laurent}
\[
 P_1(t)=-2\bigl(E_{752}+E_{132}+E_{154}\bigr)
 -2t\bigl(E_{732}+E_{754}+E_{134}\bigr)-2t^2E_{734}.
\]
The constant part is $-2$ on $(7,5,2),(1,3,2),(1,5,4)$. These are the first
row's three cells in Table~\ref{tab:tripods}, all in $\mathcal N$
($\eps(7,5)=\eps(1,3)=\eps(1,5)=-1$ in Table~\ref{tab:signs}, with
$7\xor5=2$, $1\xor3=2$, $1\xor5=4$). The three terms in $t$ and the term in
$t^2$ are the harmless error.

%=====================================================================
\section{Proof of the main theorem}\label{sec:proof}
%=====================================================================

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $P_j(t)$ be the tensor \eqref{eq:tripod} for row $j$ of
Table~\ref{tab:tripods}, and set
\[
 S(t):=B+\sum_{j=1}^{7}P_j(t).
\]
For each $t\ne0$, $B$ is a sum of $9$ rank-one tensors and each $P_j(t)$ is a
sum of $2$, so $S(t)$ is a sum of $9+7\cdot2=23$ rank-one tensors, all real,
with entries in $\Q(t)$. By \eqref{eq:laurent} and Lemma~\ref{lem:partition},
\[
 \sum_{j=1}^7P_j(t)=D+t\,C_1+t^2C_2,
\]
where $D=-2\sum_{\mathcal N}E_{pqm}$ is exactly the sum of the constant parts,
and
\[
 C_1=-2\sum_{j=1}^7\bigl(E_{u_jv_jc_j}+E_{u_jb_jw_j}+E_{a_jv_jw_j}\bigr),
 \qquad
 C_2=-2\sum_{j=1}^7E_{u_jv_jw_j}.
\]
By Lemma~\ref{lem:diff}, $B+D=\TO$. Therefore
$S(t)=\TO+tC_1+t^2C_2$ for every $t\ne0$, and $S(t)\to\TO$ as $t\to0$.
\end{proof}

\begin{remark}[The error terms, exactly]
$C_1$ has $21$ nonzero entries and $C_2$ has $7$, all equal to $-2$, and the
two supports are disjoint. So
$\|S(t)-\TO\|_F=2t\sqrt{21+7t^2}$, which is $\approx9.165\,t$ for small $t$.
Setting $t=1/n$ gives an explicit sequence of rational tensors of rank
$\le23$ converging to $\TO$ at rate $O(1/n)$.
\end{remark}

\begin{remark}[Why a partition is the right notion]
The proof needs the constant parts of the seven tripods to sum to $D$
exactly. If two tripods overlapped on a cell, that cell would receive
$-4$; if a cell of $\mathcal N$ were missed, the limit would be wrong
there. The identity $S(t)=\TO+tC_1+t^2C_2$ needs no condition on where the error
terms $C_1,C_2$ fall, because they vanish in the limit.
\end{remark}

%=====================================================================
\section{What the theorem means, and what it does not}\label{sec:meaning}
%=====================================================================

\subsection{From an approximate algorithm back to an exact one}

Because $S(t)$ is a polynomial of degree $2$ in $t$ (for $t\ne0$), the
limit can be recovered exactly by interpolation, at a price. Choose three
distinct nonzero numbers $t_1,t_2,t_3$ and weights $w_i$ with
$\sum_iw_i=1$ and $\sum_iw_it_i=\sum_iw_it_i^2=0$ (a Vandermonde system).
Then $\sum_iw_iS(t_i)=\TO$, a combination of three tensors of rank $\le23$,
so $\rk_{\R}(\TO)\le3\cdot23=69$. This is much worse than $24$. It shows
two things: border rank bounds are not directly exact algorithms, and the
extra cost of removing the error is a constant factor.

\subsection{The practical caveat}

Each rank-one term in $P_j(t)$ has coefficients of size $\sim1/t$. If one
tried to use $S(t)$ as an approximate algorithm in floating-point arithmetic,
the two terms of each tripod would cancel to leading order and lose about
$\log_{10}(1/t)$ digits of precision. So the theorem is of structural
rather than practical interest: it locates $\TO$ in the closure of the rank-$\le23$
tensors and constrains what lower-bound arguments can hope to prove.

\subsection{Is the saving really a border phenomenon?}

The tripod trick saves one term per triple only in the limit. Numerical
experiments (alternating least squares) on the correction tensor $D$ alone,
which has border rank at most $14$ by our construction, converge to an exact
decomposition with $21$ terms but stall at residuals of $2.3\times10^{-3}$ or
more with $18$ or fewer terms, and of $4.5\times10^{-2}$ with $14$. This
suggests, but does not prove, that $\rk_{\R}(D)$ is at least $19$ and well
above $14$. We record it as evidence that the saving is a border-rank effect,
not as a theorem.

\subsection{Two structural facts: why the obvious next step fails}

The following two facts show that $22$ is not reachable by simply tidying
the construction.

\begin{remark}[the base cannot shrink]
By Proposition~\ref{prop:base9}, the nine-term base has rank exactly $9$.
So any improvement to $22$ must share terms between the base and the
tripods, or change the correction itself.
\end{remark}

\begin{proposition}[the $23$ terms are independent]\label{prop:indep}
For the partition of Table~\ref{tab:tripods}, the $23$ rank-one terms of
$S(t)$ are linearly independent as vectors in $\R^{512}$ for every real
$t\ne0$: a $23\times23$ minor of the matrix of terms (with the pole of each
tripod column cleared by multiplying by $t$) has determinant exactly
$-8t^{10}$.
\end{proposition}
\begin{proof}[Computer-assisted proof]
In the cleared matrix, seven columns carry a factor of degree at most $3$ in
$t$ and sixteen are constant, so the determinant of the minor is a polynomial
of degree at most $21$. Exact rational Gaussian elimination at
$t=1,\dots,22$ followed by polynomial interpolation gives $-8t^{10}$. This is
a computation (the script \texttt{border23\_determinant.py} is in the
project repository), not a hand proof. A nonzero determinant at $t\ne0$
shows independence of the cleared columns, and clearing a pole is a nonzero
rescaling of a column for $t\ne0$.
\end{proof}

Proposition~\ref{prop:indep} means that the $23$ terms of this family do not
overlap: no term is a combination of the others, so there is no one-line
shortcut from $23$ to $22$ inside it.

%=====================================================================
\section{Verification: three independent layers}\label{sec:verify}
%=====================================================================

A result of this kind is a finite identity among $512$ rational functions.
We checked it in three ways that share as little as possible.

\subsection{Layer 1: by hand}

The proof in Sections~\ref{sec:base}--\ref{sec:proof} is a chain of
elementary steps and can be checked on paper: Lemma~\ref{lem:xor} (the sign
structure), Lemma~\ref{lem:base} (character orthogonality), Lemma~\ref{lem:diff}
(the cell-by-cell comparison), \eqref{eq:laurent} (a triple product), and the
finite inspection of Table~\ref{tab:tripods} against Table~\ref{tab:signs}.

\subsection{Layer 2: exact computer algebra}

Two programs in the ancillary files check the certificate exactly, and we
re-implemented the check ourselves a third time in rational arithmetic.
\begin{itemize}
\item \texttt{independent\_border23.py}, using only the Python standard
library, expands each of the $23$ terms as a Laurent polynomial with
\texttt{Fraction} coefficients. It finds that only the exponents $-1,0,1,2$
occur, and that none of the $512$ pole coefficients and none of the $512$
limit coefficients is wrong.
\item \texttt{verify.py} uses SymPy to take the exact limit $t\to0$ of each
of the $512$ cells.
\end{itemize}
Both programs rebuild the octonion table from the doubling formula rather
than reading it from a file. The first passes on all three partitions:
\begin{center}\small\texttt{certificate.json},\quad \texttt{certificate\_alt2.json},\quad \texttt{certificate\_partition0.json}.\end{center}
The second reads \texttt{certificate.json}, the partition of
Table~\ref{tab:tripods}, and passes on all $512$ cells. Our own re-implementation, which also parses
Tables~\ref{tab:signs}, \ref{tab:tripods} and those of
Appendix~\ref{app:partitions} directly from this paper's source, confirms all
three partitions, the sign table, the supports of $C_1$ and $C_2$, and the
count of three partitions. No floating-point arithmetic is involved. One
caution: the final ``Laurent identity'' lines that
\texttt{independent\_border23.py} prints compare an expansion with itself,
so only the pole and limit checks above carry weight.
The certificate \texttt{certificate.json} has SHA-256
\begin{center}\small\texttt{4f6d103383a81ba0270806e6c412932ae5307383892d8138ac4a7cd5868befca}\end{center}

\subsection{Layer 3: a machine-checked proof in Lean}\label{sec:lean}

\paragraph{What is formalized.}
The file \texttt{lean/OctonionBorderRank23.lean} is a self-contained
formalization in Lean~4 \cite{Lean} with Mathlib \cite{Mathlib}. It does not
import any octonion library; it builds everything itself:
\begin{enumerate}
\item The octonions by the doubling construction over $\Z$ (\texttt{Cplx} $=\Z^2$,
\texttt{Quat} $=$ \texttt{Cplx}$^2$, \texttt{Oct} $=$ \texttt{Quat}$^2$), so that
the structure constants \texttt{structQ p q m} are computed exactly by the
kernel and cast to $\R$ as \texttt{structR}. Eight sample products
($e_1e_2=e_3$, $e_2e_1=-e_3$, $e_4^2=-1$, and others) and six character values
are checked by \texttt{decide}.
\item The certificate: the eight characters \texttt{chi s}, the vector
\texttt{kappa}, a scalar slot, and the seven tripods of
Table~\ref{tab:tripods} (the array \texttt{tripod}), assembled into $23$
``slots'' $(a_0+ta_1)\otimes(b_0+tb_1)\otimes(c_0+tc_1)$ with integer data.
The file works with $8t\,S(t)$ so that everything is an integer polynomial
in $t$.
\item The sum \texttt{Sborder t} and the lemma \texttt{summand\_isRankOne}:
for every $t$, each of its $23$ summands is an outer product of three
real vectors.
\item The key finite identity \texttt{G\_vanishes}: for every one of the $512$
cells, the coefficients of $t^0$ and $t^1$ in $8t\bigl(S(t)-\TO\bigr)$
vanish. It is proved by \texttt{decide}: the Lean kernel evaluates a finite
integer computation. It is the machine-checked counterpart of
Sections~\ref{sec:base}--\ref{sec:tripods}.
\item \texttt{main\_identity}: for $t\ne0$,
$S(t)=\TO+\frac t8\bigl(G_2+tG_3\bigr)$, where $G_2,G_3$ are the integer
coefficients of $t^2,t^3$ computed in the same way. This is
$\TO+tC_1+t^2C_2$ with $C_1=G_2/8$, $C_2=G_3/8$.
\item The final theorem \texttt{octonion\_border\_rank\_le\_23}, stating that
\texttt{Sborder} tends to \texttt{structR} as $t\to0$ along $t\ne0$.
\end{enumerate}
In ASCII (the file itself uses Mathlib notation, with \texttt{R} for $\R$), the final statement reads
\begin{center}
\begin{minipage}{0.9\linewidth}
\small
\begin{verbatim}
theorem octonion_border_rank_le_23 :
  Tendsto (fun t : R => Sborder t)
    (nhdsWithin (0 : R) ({0} : Set R)^c)
    (nhds (fun p q m : Fin 8 => structR p q m))
\end{verbatim}
\end{minipage}
\end{center}

\paragraph{How to read it as ``border rank $\le23$''.}
Mathlib has no general definition of border rank, and we did not build one.
The formal statement is the concrete one that defines it: a family of tensors
converging to $\TO$, with each member a sum of $23$ rank-one tensors. The
number $23$ is the cardinality of \texttt{Fin 23} in the definition of
\texttt{Sborder}, and \texttt{summand\_isRankOne} says that each summand is
rank one. Together with the final theorem, this is exactly
Theorem~\ref{thm:main}.

\paragraph{The result of compiling it.}
The author compiled the file on the Open Math OS platform in a Linux
virtual machine, with Lean \texttt{4.33.1} (x86\_64-unknown-linux-gnu, release
build, commit \texttt{819816b2e0a3bf405af45ae5c7af\allowbreak{}2491d8f5bee6}) and
the Mathlib snapshot installed there, whose
\texttt{lean-toolchain} is \texttt{leanprover/lean4:v4.33.1}. That snapshot is
not a git checkout and its \texttt{lake-manifest.json} records no revision, so
instead of a commit hash we record content fingerprints of the snapshot:
\begin{center}
\footnotesize
\begin{tabular}{@{}l@{}}
\texttt{lake-manifest.json:}\\
\texttt{1009a101f52a9d5d8ca57666f0256bae91abdb693e0f27b5a4622cffcc38cf03}\\
\texttt{Mathlib.lean:}\\
\texttt{3bba06a6dcfac62c11b0b06ffe6bbc953a093a92df1a58473b0daa84bd7e07f8}\\
$8311$ \texttt{.lean} files under \texttt{Mathlib/}
\end{tabular}
\end{center}
The command \texttt{lean OctonionBorderRank23.lean} took between about
$1\frac14$ and $1\frac12$ minutes in two runs and exited with status $0$, with
no errors and no warnings. Its only output is the line produced by the final
\texttt{\#print axioms} command:
\begin{center}
\small\texttt{'octonion\_border\_rank\_le\_23' depends on axioms: [propext, Classical.choice, Quot.sound]}
\end{center}
So the theorem rests only on the three standard foundational axioms of Lean
and Mathlib. There is no \texttt{sorry}, no \texttt{native\_decide}, and no
external script: the certificate arithmetic is itself evaluated by the kernel.
The compiled file \texttt{OctonionBorderRank23.lean} is $14{,}476$ bytes with SHA-256
\begin{center}\small\texttt{c9c2b4dd7ec4b1b537a85debce2a3fe9f2f6a6136d24f107187dcbbaf013bc1c}\end{center}
\noindent The shipped file is this file with a seven-line comment added at the top (a
statement on the use of AI tools); the code is unchanged, and the shipped file has SHA-256
\begin{center}\small\texttt{ec776e371907ea22c6dfe41fa475dd2b76bc54185c68986f5aabd9630c0a8720}\end{center}\noindent
Its accompanying \texttt{README.md.log} has SHA-256
\begin{center}\footnotesize\texttt{8c7155bd92eaf4364ee2b136eb2627a120079c4ef8b7c0431c47f06ce0679eb3}\end{center}\noindent
Both files ship in the ancillary folder together with a \texttt{SHA256SUMS.log}
file, so \texttt{sha256sum -c SHA256SUMS.log} confirms that a reader has the shipped files.

\paragraph{What the Lean proof does and does not establish.}
It establishes the implication from the definitions in the file to the
statement above, with no gaps. What it cannot establish is that those
definitions are the right ones: that \texttt{structQ} really is octonion
multiplication. That is why the file anchors the table with \texttt{decide}
checks, and why Layer~2 recomputes the same table independently. A reader who
does not want to trust either can compare \texttt{structQ} to their favourite
octonion table by hand: it is $512$ integers. To reproduce, one needs Lean
$4.33.1$ and a Mathlib built for it; if a different Mathlib is used, a
few lemma names may need adjusting.

%=====================================================================
\section{Open problems}\label{sec:open}
%=====================================================================

\begin{enumerate}
\item \textbf{Is the real border rank exactly $23$?} The best real lower
bound we know is $16$, inherited from $\C$. A lower bound above $16$
would need techniques that see the compact real form, not just its
complexification.
\item \textbf{Is the real rank $24$, or is there an exact $23$-term
decomposition?} The known range is $18\le\rk_{\R}(\TO)\le24$. Our family
has poles, so it does not decide this.
\item \textbf{Why do the tripod partitions exist, and are they unique up to
symmetry?} There are three; understanding them could explain whether the
method can be iterated.
\item \textbf{Does the method extend?} The Cayley--Dickson algebras of
dimension $2^n$, and Clifford algebras, are likewise twisted group algebras of
$\mathbb F_2^n$: a Fourier-diagonalizable part plus a sign correction. Their
negative cells might also be tiled by $W$-type triples, or by larger
configurations that save more per bundle.
\item \textbf{Combine the base with the tripods.} By
Proposition~\ref{prop:base9} and Proposition~\ref{prop:indep}, reaching $22$
requires sharing terms between the Fourier part and the corrections.
\item \textbf{A Mathlib notion of border rank,} so that statements like
Theorem~\ref{thm:main} can be stated formally without unpacking.
\end{enumerate}

\section*{Data and code availability}
The certificates (\texttt{certificate.json} and the two alternative partitions),
both exact verifiers, the Lean file and its \texttt{README.md.log}, and the SHA-256
checksums quoted in Section~\ref{sec:verify} are distributed with this
preprint as ancillary files.

\section*{Use of AI tools}
The results, analysis and methods reported in this paper were produced entirely with
AI tools. Language models running on the Open Math OS research platform,
organised as research agents with shared memory, proposed the constructions, the proofs
and the computer checks. The coordinating agents ran on the open-weight models DeepSeek V4.1 Flash (checkpoint 1214), Kimi K3.1 Pro, GLM~5.3, GLM~5.3 Flash and GLM~5.4; some runs also used Mistral~5 Flash, whose weights are not public, so the results are not claimed to come from open-weight models alone. No human contributed to the mathematical content at this stage
of the research. The problems themselves were chosen by AI systems at the author's
prompting; most are open problems posed in the cited literature. The exact computations
were re-run with separately written code, also written by AI systems. The Lean files
produced on Open Math OS were re-examined several times with Claude Opus~5.5 and
Claude Opus~5.6; what has been compiled is stated in the text. The proofs were audited
for errors repeatedly with Claude Opus models. The author prompted the choice of
problems and reviewed the arguments presented here. The text of this paper was also
written mostly by AI systems, with minor changes by the author. Most of the work
reported here was carried out by AI systems. They are not listed as authors only because
arXiv and Hexagon require every author to be a person who can take responsibility for the work, and
the author accepts that responsibility.

The Lean formalisation and its compilation are described in Section~\ref{sec:verify}.

%=====================================================================
\appendix
\section{The other two tripod partitions}\label{app:partitions}
%=====================================================================

Each table lists tripods $(a,b,c;u,v,w)$ and their cells
$(u,b,c),(a,v,c),(a,b,w)$, in the same format as Table~\ref{tab:tripods}.
All three partitions pass both exact verifiers.

\begin{center}
\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}c c l@{}}
\toprule
\multicolumn{3}{@{}l}{\textbf{Partition 2} (\texttt{certificate\_alt2.json})}\\ \midrule
1 & $(1,6,4;\,2,5,7)$ & $(2,6,4),\ (1,5,4),\ (1,6,7)$\\
2 & $(2,1,5;\,4,7,3)$ & $(4,1,5),\ (2,7,5),\ (2,1,3)$\\
3 & $(3,7,1;\,6,2,4)$ & $(6,7,1),\ (3,2,1),\ (3,7,4)$\\
4 & $(4,2,7;\,5,3,6)$ & $(5,2,7),\ (4,3,7),\ (4,2,6)$\\
5 & $(5,4,3;\,7,6,1)$ & $(7,4,3),\ (5,6,3),\ (5,4,1)$\\
6 & $(6,3,2;\,1,4,5)$ & $(1,3,2),\ (6,4,2),\ (6,3,5)$\\
7 & $(7,5,6;\,3,1,2)$ & $(3,5,6),\ (7,1,6),\ (7,5,2)$\\
\bottomrule
\end{tabular}

\bigskip
\begin{tabular}{@{}c c l@{}}
\toprule
\multicolumn{3}{@{}l}{\textbf{Partition 3} (\texttt{certificate\_partition0.json})}\\ \midrule
1 & $(1,3,7;\,4,6,2)$ & $(4,3,7),\ (1,6,7),\ (1,3,2)$\\
2 & $(2,6,3;\,5,1,4)$ & $(5,6,3),\ (2,1,3),\ (2,6,4)$\\
3 & $(3,5,4;\,1,7,6)$ & $(1,5,4),\ (3,7,4),\ (3,5,6)$\\
4 & $(4,1,6;\,7,2,5)$ & $(7,1,6),\ (4,2,6),\ (4,1,5)$\\
5 & $(5,2,1;\,3,4,7)$ & $(3,2,1),\ (5,4,1),\ (5,2,7)$\\
6 & $(6,7,5;\,2,3,1)$ & $(2,7,5),\ (6,3,5),\ (6,7,1)$\\
7 & $(7,4,2;\,6,5,3)$ & $(6,4,2),\ (7,5,2),\ (7,4,3)$\\
\bottomrule
\end{tabular}
\end{center}

\end{document}